%% file: paper.tex
\documentclass[final,3p,11pt,nonatbib,nopreprintline]{elsarticle}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amsthm,amssymb,mathtools,newtxtext,newtxmath}
\usepackage{microtype,booktabs,enumitem,needspace,etoolbox,placeins}
\usepackage[hyphens]{url}
\usepackage{hyperref}
\usepackage{bookmark}
\newcommand{\papertitle}{Cyclic operators and cyclotomic invariant-subspace polynomials over finite fields}
\hypersetup{pdftitle={\papertitle},
 pdfsubject={Recognition, unit-circle roots, realization and sampling},
 pdfauthor={Yihan Yu and Jiale He},pdfkeywords={finite fields, invariant subspaces, cyclic operators, cyclotomic polynomials},
 hidelinks,bookmarksnumbered=true,pdfdisplaydoctitle=true}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Aut}{Aut}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.2em,itemsep=1pt,topsep=4pt,parsep=0pt}
\allowdisplaybreaks[1]
\pretocmd{\section}{\Needspace{6\baselineskip}}{}{}
\pretocmd{\subsection}{\Needspace{5\baselineskip}}{}{}
\AtBeginEnvironment{theorem}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{proposition}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{lemma}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{corollary}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{example}{\Needspace{4\baselineskip}}
\begin{document}
\pdfbookmark[0]{\papertitle}{title}
\begin{frontmatter}
\title{Cyclic operators and cyclotomic invariant-subspace\\
polynomials over finite fields}

\author[lzu]{Yihan Yu}
\author[zjut]{Jiale He}
\address[lzu]{Cuiying Honors College, Lanzhou University, Lanzhou, China\\
{\normalfont\href{mailto:2146538631@qq.com}{\texttt{2146538631@qq.com}}\quad
\href{https://orcid.org/0009-0000-8327-9251}{ORCID 0009-0000-8327-9251}}}
\address[zjut]{College of Computer Science and Technology,
Zhejiang University of Technology, Hangzhou, China\\
{\normalfont\href{mailto:2696353226@qq.com}{\texttt{2696353226@qq.com}}\quad
\href{https://orcid.org/0009-0005-5151-8621}{ORCID 0009-0005-5151-8621}}}

\begin{abstract}
Let \(X_B(z)\) count the invariant subspaces of a linear operator
\(B\) over \(\F_q\) by dimension. A cyclic vector exists precisely
when the number of invariant \(i\)-spaces is at most \(q^i\) for
each \(i\) up to half the dimension. We determine which coefficients
a fixed test must inspect. We then classify the operators for which
every complex zero of \(X_B\) has modulus one.
Besides cyclic operators, the only possibilities arise over \(\F_2\)
from linear primary components of type \((2,1)\). We characterize
the realizable cyclotomic products by a divisibility matching and
count the similarity classes realizing each product. Among binary
matrices passing the root test, the noncyclic proportion tends to
\(49/625\) for all matrices and \(1/25\) for invertible matrices.
Under uniform sampling of the passing classes the corresponding
proportions are exactly \(33/289\) from dimension eight and
\(1/17\) from dimension five.
\end{abstract}

\end{frontmatter}
\thispagestyle{plain}

\section{Introduction}\label{sec:intro}

Let \(q\) be a prime power, \(V=\F_q^n\) with \(n\ge1\), and
\(B\in M_n(\F_q)\). A vector \(v\in V\) is \emph{cyclic} for \(B\)
if \(v,Bv,\ldots,B^{n-1}v\) form a basis. We say that \(B\) is
\emph{cyclic} if it admits such a vector. For \(0\le i\le n\) put
\[
 X_i(B)=\#\{W\le V:\dim_{\F_q}W=i,\ B(W)\subseteq W\},\qquad
 X_B(z)=\sum_{i=0}^n X_i(B)z^i .
\]
Throughout, \(X_i=X_i(B)\) and \(X=X_B\) when \(B\) is understood.

The primary data of \(B\) determine these counts
\cite{Fripertinger,PrasadRamSplitting}. Brickman and Fillmore
\cite[Theorem~4]{BrickmanFillmore} characterized cyclicity by
distributivity of the invariant-subspace lattice. Do \(q\) and the \(n+1\)
counts \(X_i\) determine cyclicity without any incidence data?

A short argument with primary modules answers this question. As
usual, \(B\) defines an \(R=\F_q[x]\)-module by \(xv=Bv\). A block
at a monic irreducible \(f\) means a summand \(R/(f^e)\).

\begin{proposition}[The first obstruction]\label{prop:first}
Let \(b\) be the smallest degree of an irreducible at which there
are at least two blocks, with \(\min\varnothing=\infty\). Then
\[
 b=\min\{i:1\le i\le\lfloor n/2\rfloor,\ X_i>q^i\}.
\]
In particular, \(B\) is cyclic if and only if \(X_i\le q^i\)
throughout this range.
\end{proposition}

\begin{proof}
An invariant subspace splits under the primary projections.
For \(i<b\), only components of degree at most \(i\) can contribute.
Their sum is cyclic by coprimality, say \(R/(H)\).
Its \(i\)-dimensional submodules are the ideals \((H/g)/(H)\)
indexed by monic degree-\(i\) divisors \(g\) of \(H\). There are at most
\(q^i\) such polynomials. If \(b\) is finite, choose a corresponding
\(f\). The kernel of \(f(B)\) contains a copy of \((R/(f))^2\).
Its \(q^b+1\) lines over \(R/(f)\) give distinct invariant \(b\)-spaces
over \(\F_q\), and \(2b\le n\). Finally, a module is cyclic precisely
when every nonzero primary component has one block.
\end{proof}

This test assumes that the counts come from an operator. It neither
computes them from a matrix nor decides whether an arbitrary list can
occur. Section~\ref{sec:queries} shows how many of the counts a fixed
test needs and studies adaptive queries. In dimension five the optimal
worst-input expected cost for exact counts is twice the optimum on
an operator with irreducible characteristic polynomial
(Example~\ref{ex:five}).

\subsection{Which operators give cyclotomic polynomials?}
A single block of degree \(d\) and length \(e\) contributes
\(1+z^d+\cdots+z^{de}\) to the product for \(X_B\). In particular,
for cyclic \(B\) all zeros of \(X_B\) lie on the unit circle. Our main
classification determines precisely when the converse fails. Put
\(D_m(z)=\prod_{j=1}^m(1-z^j)\). We call a monic integer polynomial
\emph{cyclotomic} if it is a product of cyclotomic polynomials
\(\Phi_r\), with repetitions allowed.

\begin{theorem}[The unit-circle condition]\label{thm:criterion}
For every \(B\in M_n(\F_q)\), the following conditions are equivalent.
\begin{enumerate}
\item Every complex zero of \(X_B\) has modulus one.
\item \(X_B\) divides \(D_{2n}\) in \(\Z[z]\).
\item Each primary component is cyclic, except that when \(q=2\)
a component for a linear factor may have two blocks of sizes \(2,1\).
\end{enumerate}
The operator \(B\) is cyclic if and only if these conditions hold and
\(X_1\le q\). For \(q>2\) the inequality is redundant.
\end{theorem}

\noindent
The equivalent conditions say that \(X_B\) is cyclotomic.
Given the counts, set \(R_0=1\) and compute
\[
 R_j=(1-z^j)R_{j-1}\bmod X_B,\qquad 1\le j\le 2n .
\]
Since \(R_j\equiv D_j\pmod{X_B}\), the root condition is exactly
\(R_{2n}=0\). The cutoff is sharp (Remark~\ref{rem:sharp-cutoff}).
This calculation takes place over the integers.

\begin{example}[Dependence on the field]\label{ex:binary}
Over \(\F_2\) the operator \(J_2(0)\oplus J_1(0)\) has three invariant
lines, all in its kernel. Its invariant planes are the three planes
containing its image, since it acts as zero on every one-dimensional
quotient by an invariant plane. Thus \(X_B=(1+z)^3\), but its minimal
polynomial has degree two. Over \(\F_3\) the cyclic operator
\(\operatorname{diag}(0,1,2)\) gives the same polynomial.
\end{example}

\subsection{Splitting lines and the information retained by the counts}
A subspace \(W\) is \(B\)-splitting of order \(d\) if
\(V=W\oplus BW\oplus\cdots\oplus B^{d-1}W\) and
\(d\dim W=n\). Splitting and anti-invariant subspace counts have been
studied in \cite{AggarwalRam,AggarwalRamKrylov,PrasadRamSplitting,PrasadRam}.
Aggarwal and Ram \cite[Corollaries~2.4--2.5]{AggarwalRamKrylov}
give existence criteria in terms of invariant factors or primary
partitions. A line is splitting precisely when it is spanned by a
cyclic vector. For fixed \(q\), Proposition~\ref{prop:first} decides
existence from \(X_B\), but the number of splitting lines can vary.

\begin{example}[Splitting lines in dimension six]\label{ex:companion}
Let \(f,g\in\F_q[x]\) be monic irreducibles of degrees two and four,
respectively, and write \(C(\chi)\) for the companion matrix of \(\chi\).
The matrices \(C(f^3)\) and \(C(fg)\) have the same counts. Indeed,
for each characteristic polynomial \(\chi\), the invariant subspaces
correspond to ideals of \(\F_q[x]/(\chi)\), one for each monic divisor
of \(\chi\). Thus in both cases
\[
 X_B(z)=1+z^2+z^4+z^6=(1+z^2)(1+z^4).
\]
The fractions of all vectors that are cyclic are \(1-q^{-2}\) and
\((1-q^{-2})(1-q^{-4})\), respectively, since the generators are
the units of \(\F_q[x]/(\chi)\). Multiplication by \(q^6/(q-1)\)
gives the two different numbers of splitting lines, in agreement
with Ghorpade and Ram \cite[Proposition~4.4]{GhorpadeRam}.
Table~\ref{tab:six} lists all realizing classes over \(\F_2\).
\end{example}

\subsection{Realization and enumeration}
Example~\ref{ex:companion} raises a second question. For a given
polynomial \(X\), which similarity classes over \(\F_q\) have
\(X_B=X\)? We call this set of classes the \emph{fiber} of \(X\).
For cyclotomic \(X\) we first remove any forced binary exceptions.
After cancellation we match each denominator exponent to a multiple
among the numerator exponents, subject to the number of irreducibles
available in each degree. This decides existence
(Theorem~\ref{thm:realization}). Counting classes requires keeping
track of the factors that can cancel (Corollary~\ref{cor:class-count}).

The proof of Theorem~\ref{thm:criterion} occupies
Sections~\ref{sec:primary}--\ref{sec:global-criterion}.
For a noncyclic primary component with residue field of size \(Q\),
every interior coefficient of its submodule polynomial is \(1+Q\)
modulo \(Q^2\). Reciprocal power sums reduce the unit-circle condition
to degrees \(2,3,5\). Nonnegativity leaves only the binary exception.
Section~\ref{sec:realization} treats realization. Sections~\ref{sec:law}
and~\ref{sec:tail} then measure the frequency of the exception under
two sampling rules. Uniform class probabilities stabilize in finite
dimension. We show how a random vector converts uniform matrix draws
into uniform draws of the passing classes (Proposition~\ref{prop:mark}).
For uniform matrices, the error after the second term has a generating
function with a natural boundary (Theorem~\ref{thm:rate}).
Section~\ref{sec:conclusion} discusses the scope of the results.

\input{criterion}
\input{realization}
\input{distribution}

\input{tail}
\input{checks}

\input{bibliography}
\end{document}

%% file: criterion.tex
\section{Primary components and dimension queries}\label{sec:primary}

\subsection{Counting submodules of a primary component}

Let \(R=\F_q[x]\) act on \(V\) by \(xv=Bv\). For each monic irreducible
factor \(f\) of the characteristic polynomial, write \(d_f=\deg f\) and
let \(\lambda_f\) be the partition giving the elementary divisors at \(f\).
Thus
\[
 V=\bigoplus_f V_f,\qquad
 V_f\simeq \bigoplus_{i=1}^{r_f} R/(f^{\lambda_{f,i}}).
\]
The projections onto the \(V_f\) are polynomials in \(B\), by the Chinese
remainder theorem. Every invariant subspace therefore splits as the direct
sum of its intersections with the \(V_f\), and these intersections can be
chosen independently. Also, \(B\) is cyclic if and only if every
\(\lambda_f\) has one part. Indeed, a generator of \(V_f\) must generate
the \(r_f\)-dimensional vector space \(V_f/fV_f\) over \(R/(f)\).
Conversely, generators of the cyclic primary components combine to give
a generator of \(V\) by the same projection argument.

Fix \(f\), put \(d=\deg f\) and \(Q=q^d\), and write
\[
 C_l=R/(f^l),\qquad M_\lambda=\bigoplus_i C_{\lambda_i},\qquad
 P_\lambda(t)=\sum_{W\le_R M_\lambda}t^{\ell(W)}.
\]
Here \(\ell(W)=\dim_{\F_q}(W)/d\) is the composition length, since each
simple factor is isomorphic to \(R/(f)\). We suppress \(Q\) in
\(P_\lambda\). The recurrence below shows that the only dependence on
\(f\) is through \(Q\). The primary decomposition gives
\begin{equation}\label{eq:primary-product}
 X(z)=\prod_f P_{\lambda_f}(z^{d_f}),
 \qquad Q=q^{d_f}\ \text{in the factor indexed by } f .
\end{equation}
This is the primary factorization in
\cite[Eqs.~(2.3)--(2.4) and Theorem~2.4]{PrasadRamSplitting}.
Its flag analogue appears in
\cite[Proposition~2.11]{Ram}.

For \(e=|\lambda|\), the polynomial \(P_\lambda\) is monic of degree \(e\)
and has constant term \(1\). In particular \(P_{\varnothing}=1\).
The submodules of \(C_e\) form a chain, so
\begin{equation}\label{eq:chain}
 P_{(e)}(t)=1+t+\cdots+t^e.
\end{equation}

\begin{lemma}\label{lem:primary-recurrence}
Let \(\lambda=(l,\mu)\), where \(l\) is a largest part, and let
\(\lambda^-\) be obtained by reducing this part by one, omitting a zero
part and reordering. Then
\begin{equation}\label{eq:primary-recurrence}
 P_\lambda(t)=tP_{\lambda^-}(t)+P_\mu(Qt).
\end{equation}
If \(\lambda\) has at least two parts, then
\begin{equation}\label{eq:inner-coefficients}
 [t^i]P_\lambda(t)\equiv 1+Q\pmod{Q^2}
 \qquad (1\le i<e).
\end{equation}
\end{lemma}

\begin{proof}
The argument for the recurrence is the submodule version of the
divisor recurrence of Bhowmik \cite[Theorem~1, p.~171]{Bhowmik} and its group-theoretic
proof by Ramar\'e \cite[Eq.~(4) and Remark~1]{Ramare}.
Let \(S\) be the unique simple submodule of the chosen summand \(C_l\).
Submodules containing \(S\) correspond, on taking the quotient by \(S\),
to submodules of \(M_{\lambda^-}\), with a decrease of one in length.
Every other submodule meets \(C_l\) trivially and is the graph of a unique
homomorphism from some \(U\le_R M_\mu\) to \(C_l\). Each cyclic summand
of \(U\) has length \(s\le l\), since \(f^l U=0\). The image of its
generator may be any of the \(Q^s\) elements of \(C_l\) killed by \(f^s\).
Thus there are \(Q^{\ell(U)}\) graphs over \(U\), proving
\eqref{eq:primary-recurrence}.

Reduction modulo \(Q\) and induction on \(e\) first give
\(P_\lambda(t)\equiv 1+t+\cdots+t^e\pmod Q\) for every partition.
When \(\mu\ne\varnothing\), it follows that
\(P_\mu(Qt)\equiv 1+Qt\pmod{Q^2}\).
Shortening a largest part of a partition with at least two parts leaves
at least two parts whenever the remaining size is at least two.
Starting with \(P_{(1)}=1+t\), a second induction in
\eqref{eq:primary-recurrence} now gives \eqref{eq:inner-coefficients}.
\end{proof}

\input{queries}

\section{A congruence for polynomials with roots on the unit circle}
\label{sec:congruence}

The coefficient congruence alone imposes strong restrictions on the
roots. In the next proposition \(Q\) need not be a prime power, and the
coefficients may have either sign. For comparison, reduction modulo
a prime \(p\mid Q\) gives the setting of Borwein, Dobrowolski and
Mossinghoff \cite[Lemma~2.3]{BDM}. Their result bounds the possible
orders of cyclotomic factors. Here the additional information modulo
\(Q^2\) restricts the degree of the whole product.

\begin{proposition}\label{prop:congruence}
Let \(Q\ge 2\) be an integer. Suppose that
\[
 P(t)=1+\sum_{i=1}^{e-1}a_it^i+t^e\in\Z[t],\qquad e\ge 2,
\]
satisfies \(a_i\equiv 1+Q\pmod{Q^2}\) for \(1\le i<e\).
All complex roots of \(P\) lie on the unit circle if and only if
\(Q=2\) and \(P\) is one of
\[
 1-t+t^2,\qquad (1-t)^2(1+t),\qquad (1+t)^3.
\]
Only the last polynomial has nonnegative coefficients.
\end{proposition}

\begin{proof}
Suppose that all roots have modulus one. Set \(L=e+1\) and
\(C(t)=(1-t)P(t)\). The coefficient hypothesis gives
\begin{equation}\label{eq:C-mod}
 C(t)\equiv 1-t^L+Q(t-t^{L-1})\pmod{Q^2}.
\end{equation}
By Kronecker's theorem \cite[Theorem~2]{Damianou}, the monic polynomial
\(-C\) is a product of cyclotomic polynomials.

\medskip
\noindent\emph{Power sums in unit classes.}
Let \(M\) be the least common multiple of the orders of the complex
roots of \(C\). For \(j\ge1\) set
\[
 \Delta_j=[t^j]\frac{tC'(t)}{C(t)}
          =-\sum_{\alpha}\alpha^{-j}.
\]
The identity follows from \(C(t)=\prod_\alpha(1-t/\alpha)\), with
multiplicities. Each cyclotomic factor contributes the negative of
a Ramanujan sum \cite[Eq.~(2.2) and Theorem~3.1]{Nicol}.

Fix a unit class \(a\) modulo \(L\). By the Chinese remainder theorem
choose a positive integer \(j\) such that
\[
 j\equiv a\pmod L,\qquad
 j\equiv1\pmod{\ell}\quad\text{for each prime }\ell\mid M
                                  \text{ with }\ell\nmid L.
\]
Then \(\gcd(j,M)=1\), since each prime dividing both \(M\) and \(L\)
is coprime to \(j\). The map \(\alpha\mapsto\alpha^j\) permutes the
roots of each cyclotomic factor. Consequently
\begin{equation}\label{eq:unit-sum}
 \Delta_j=\Delta_1=a_1-1\equiv Q\not\equiv 0\pmod{Q^2}.
\end{equation}

\noindent\emph{Support modulo \(Q^2\).}
In \(\Z[[t]]\) we may factor \(1-t^L\) out of
\eqref{eq:C-mod}. Taking the logarithmic derivative and multiplying by
\(t\) gives
\begin{equation}\label{eq:power-support}
 \frac{tC'(t)}{C(t)}
 \equiv -\frac{Lt^L}{1-t^L}
   +Qt\frac{d}{dt}\left(\frac{t-t^{L-1}}{1-t^L}\right)
 \pmod{Q^2}.
\end{equation}
Indeed, for \(H=(t-t^{L-1})/(1-t^L)\), both \(1-t^L\) and \(1+QH\)
have constant term one. Their inverses exist modulo \(Q^2\), and
\(QH'/(1+QH)\equiv QH'\pmod{Q^2}\). This calculation requires no
division by \(Q\) or by the coefficient index.
The only exponents on the right of \eqref{eq:power-support} are
congruent to \(0,1\) or \(-1\) modulo \(L\).
For each unit class the representative chosen in
\eqref{eq:unit-sum} has nonzero coefficient modulo \(Q^2\). Hence
every such class is \(1\) or \(-1\) modulo \(L\).
Since \(L\ge 3\), the condition \(\varphi(L)\le 2\) leaves precisely
\(L=3,4,6\).

\medskip
\noindent\emph{The three remaining degrees.}
Put \(a=a_1\). As \(a\) is the negative sum of the reciprocal roots
of \(P\), we have \(|a|\le e\). Also \(P(t)=t^eP(t^{-1})\), since
complex conjugation permutes the roots and agrees with inversion on the
unit circle. For \(e=2\) the only possibility is \(Q=2\) and \(a=-1\).
For \(e=3\) we obtain \(Q=2\) and \(a_1=a_2\in\{-1,3\}\).
These cases give the three displayed polynomials.

For \(e=5\), equality \(a=-5\) would force every root to be \(1\),
contradicting \(P(0)=1\). Hence \(-4\le a\le 5\). The congruence for
\(a\) leaves only
\[
 (Q,a)\in\{(2,-1),(2,3),(3,4),(4,5)\}.
\]
Indeed, \(1+Q+Q^2\ge 7\), and \(1+Q-Q^2\le -5\) for \(Q\ge 3\).
Write \(a_2=a+kQ^2\) with \(k\in\Z\). By reciprocity, with
\(y=t+t^{-1}\) we have
\[
 P(t)=t^2(1+t)F(y),\qquad F(y)=y^2+(a-1)y+kQ^2-1.
\]
Both roots of \(F\) must belong to \([-2,2]\), since for any root \(y\)
each solution of \(t^2-yt+1=0\) is a root of \(P\).
In all four cases \(|a-1|=Q\). If \(k\ge 1\), the discriminant is at most
\(4-3Q^2<0\). If \(k\le 0\), then
\[
 \min\{F(-2),F(2)\}=3-2Q+kQ^2<0,
\]
so \(F\) has a root outside \([-2,2]\). This excludes \(e=5\).
Conversely, the three polynomials in the statement satisfy the
congruence at \(Q=2\) and all their roots have modulus one.
\end{proof}

\begin{theorem}\label{thm:local}
For a nonempty partition \(\lambda\) and residue field of size \(Q\),
all roots of \(P_\lambda\) lie on the unit circle if and only if
\(\lambda\) has one part or \(Q=2\) and \(\lambda=(2,1)\).
\end{theorem}

\begin{proof}
For a single part the assertion follows from \eqref{eq:chain}.
For at least two parts, Lemma~\ref{lem:primary-recurrence},
Proposition~\ref{prop:congruence} and nonnegativity force \(Q=2\),
\(e=3\) and \(P_\lambda(t)=(1+t)^3\). If \(\lambda\) has \(r\)
parts, the simple submodules are the lines in the \(r\)-dimensional
\(R/(f)\)-space annihilated by \(f\) in \(M_\lambda\). Thus
\[
 [t]P_\lambda(t)=\frac{Q^r-1}{Q-1}.
\]
At \(Q=2\) a coefficient of \(3\) gives \(r=2\), hence \(\lambda=(2,1)\).
Conversely, \eqref{eq:primary-recurrence} gives
\(P_{(2,1)}(t)=t(1+3t+t^2)+1+2t=(1+t)^3\) at \(Q=2\).
\end{proof}

\section{The global criterion}\label{sec:global-criterion}

\begin{proof}[Proof of Theorem~\ref{thm:criterion}]
For \(d\ge 1\), the roots of \(P(z^d)\) are all on the unit circle
exactly when the same holds for \(P\). Applying Theorem~\ref{thm:local}
to each factor in \eqref{eq:primary-product} therefore proves the
equivalence between the root condition and the condition on the primary
partitions.

Suppose these conditions hold. A component of degree \(d\) and
partition \((e)\) contributes
\[
 \frac{1-z^{d(e+1)}}{1-z^d}.
\]
The exceptional component has \(q=2\) and \(d=1\), and contributes
\((1+z)^3\). This is a product of three factors of the displayed form
with \(d=e=1\). All three formal factors use a single irreducible
polynomial. We can therefore write
\begin{equation}\label{eq:geometric-product}
 X(z)=\prod_i\frac{1-z^{d_i(e_i+1)}}{1-z^{d_i}},
 \qquad \sum_i d_i e_i=n,\qquad d_i,e_i\ge 1.
\end{equation}
For any \(r\ge 1\), the multiplicity of \(\Phi_r(z)\) in \(X\) is at most
the number of numerator exponents divisible by \(r\). Since the sum of
all numerator exponents is \(\sum_i d_i(e_i+1)\le 2n\), this multiplicity
is at most \(\lfloor 2n/r\rfloor\), exactly the multiplicity in \(D_{2n}\).
Hence \(X\mid D_{2n}\) in \(\Z[z]\). Conversely, all zeros of
\(D_{2n}\) have modulus one.

Finally, only linear primary factors contribute to \(X_1\).
For a cyclic operator each contributes one, and there are at most \(q\)
such factors. Under the root condition, a noncyclic operator must have
an exceptional component, which alone contributes three invariant lines
over \(\F_2\). Thus \(X_1\le q\) distinguishes the cyclic operators,
and the extra condition is redundant when \(q>2\).
\end{proof}

\begin{remark}\label{rem:exception-count}
Over \(\F_2\), suppose all roots of \(X\) have modulus one.
If \(c\) linear primary components have partition \((2,1)\) and \(l\)
have a single part, then \(X_1=3c+l\) and \(c+l\le 2\).
In particular \(X\) determines the number of exceptional components
as \(\lfloor X_1/3\rfloor\).
\end{remark}

\begin{remark}\label{rem:sharp-cutoff}
The index \(2n\) is best possible among tests using \(D_m\).
Over every finite field the companion matrix of an irreducible polynomial
of degree \(n\) is cyclic and has \(X(z)=1+z^n\). A primitive
\(2n\)-th root of unity is a zero of \(X\) and is not a zero of
\(D_{2n-1}\).
\end{remark}

The counts by subgroup order determine the isomorphism type within
the class of finite abelian \(p\)-groups \cite{Hironaka}.
For noncyclic members of this class, the interior congruence
\eqref{eq:inner-coefficients} with \(Q=p\) also follows from
Murai \cite[Theorem~D]{Murai}. The recurrence gives an application
of the local classification to the full subgroup polynomial.

\begin{corollary}\label{cor:abelian}
Let \(G\) be a nontrivial finite abelian \(p\)-group. All complex roots of
\[
 P_G(t)=\sum_{H\le G}t^{\log_p|H|}
\]
lie on the unit circle if and only if \(G\) is cyclic or
\(G\simeq \Z/4\Z\oplus\Z/2\Z\).
\end{corollary}

\begin{proof}
Write \(G\) as a direct sum of cyclic groups of orders \(p^{\lambda_i}\).
The proof of \eqref{eq:primary-recurrence} applies with \(Q=p\).
Indeed, in a largest cyclic summand of order \(p^l\) there is a unique
subgroup of order \(p\), and a homomorphism into that summand from a
cyclic group of order \(p^s\), \(s\le l\), has \(p^s\) choices.
The recurrence and the initial value \(1\) identify \(P_G\) with
\(P_\lambda\) at \(Q=p\). The result follows from
Theorem~\ref{thm:local}.
\end{proof}

\begin{remark}\label{rem:rank}
Counting by lattice rank instead of dimension loses the conclusion
even for fixed \(q,n\). Let \(C(f_i)\) be the companion matrix of a
monic irreducible of degree \(i\) over \(\F_2\). Consider the operators
\[
 J_2(0)\oplus J_1(0)\oplus C(f_4),\qquad
 J_1(0)\oplus J_1(1)\oplus C(f_2)\oplus C(f_3).
\]
Both have dimension seven. Lattice rank is composition length, so
their rank polynomials are both \((1+t)^4\), by Theorem~\ref{thm:local}
and \eqref{eq:chain}. Only the second operator is cyclic. Counting by
dimension distinguishes them already at \(X_1\), which is \(3\) and
\(2\), respectively.
\end{remark}

%% file: queries.tex
\subsection{Which dimensions must be inspected?}\label{sec:queries}
Fix \(q,n\) and put \(m=\lfloor n/2\rfloor\). We assume access to the
counts of an actual operator. An exact query returns \(X_j\) for one
dimension \(j\). Since \(X_j=X_{n-j}\), it suffices to query
\(1\le j\le m\). Indeed, taking annihilators passes from \(B\) to its
transpose, which is similar to \(B\). A weaker query returns only
the bit \(\mathbf1_{\{X_j>q^j\}}\) for \(1\le j\le m\).
We charge one per query. Randomized tests must terminate almost surely
and have error at most \(\varepsilon\) on each input, where
\(0\le\varepsilon<1/2\). We allow coins of any prescribed bias.

\begin{proposition}\label{prop:queries}
A deterministic test with fixed query dimensions decides cyclicity
only if it inspects at least one of \(i,n-i\) for every \(1\le i\le m\).
Thus its optimal cost is \(m\). For the bit queries, the minimum over
adaptive randomized tests of the worst-input expected cost is
\((1-2\varepsilon)m\). Both assertions hold even for invertible operators.
\end{proposition}

\begin{proof}
For each \(i\) choose an irreducible \(f\) of degree \(i\) with
nonzero constant term. At \(n=2i\) compare the partitions \((2)\) and
\((1,1)\) at \(f\). Their polynomials are
\[
 1+z^i+z^{2i}\quad\text{and}\quad 1+(q^i+1)z^i+z^{2i}.
\]
For \(n>2i\) with \(n\ne3i\), add the same simple summand of degree
\(n-2i\) with nonzero constant term to both modules. This multiplies
both polynomials by \(1+z^{n-2i}\). At \(n=3i\) use \((3)\) and
\((2,1)\) at \(f\) instead. By \eqref{eq:primary-recurrence} the
difference is \(q^i(z^i+z^{2i})\). Each pair consists of a cyclic
and a noncyclic operator differing in their counts only at \(i,n-i\).
This proves necessity. Proposition~\ref{prop:first} gives sufficiency.

The noncyclic example indexed by \(i\) has just one positive bit, at
\(i\). All other first-half counts are at most two, even when
\(2i=n-2i\). A simple module of degree \(n\) has only zero bits.
Couple the two runs by using the same random choices. The probabilities
of declaring cyclic differ by at least \(1-2\varepsilon\), and the runs
agree until the query at \(i\). Thus on the simple input each \(i\)
is inspected with probability at least \(1-2\varepsilon\).
Summing gives the bound. With probability \(1-2\varepsilon\) inspect
all bits and otherwise toss a fair coin to attain it.
\end{proof}

For exact queries the preceding pairs have different cyclic members.
We can nevertheless obtain a sharp bound on a common input.
For \(1\le i\le m\) put
\[
 S_i=\{i,\min(2i,n-2i)\}\setminus\{0\}.
\]
The noncyclic example indexed by \(i\) has first-half support exactly
\(S_i\). Conversely, every noncyclic input has support containing some
\(S_i\). The two-dimensional space over \(R/(f)\) in the proof of
Proposition~\ref{prop:first} gives both an invariant \(i\)-space and an
invariant \(2i\)-space, where \(i=\deg f\). We use symmetry to fold
\(2i\) into the first half. When \(2i=n\) the endpoint adds no information.

\begin{theorem}[Cost on a simple module]\label{thm:cost}
Let \(\mathsf C_n(\theta)\) be the minimum expected size of a random
subset of \(\{1,\ldots,m\}\) meeting each \(S_i\) with probability at
least \(\theta\). Among adaptive exact-query tests correct with error
at most \(\varepsilon\) on every input, the least expected cost on an
operator with irreducible characteristic polynomial is
\[
 (1-\varepsilon)\mathsf C_n\left(\frac{1-2\varepsilon}{1-\varepsilon}\right).
\]
The same formula holds under an invertibility promise.
\end{theorem}

\begin{proof}
On the input with all interior counts zero, let \(c\ge1-\varepsilon\)
be the probability of declaring cyclic. Conditional on that answer,
the set of inspected dimensions must meet every \(S_i\) with probability
at least \(1-\varepsilon/c\). Otherwise, with unconditional probability
greater than \(\varepsilon\), the same random choices give the same
answer on the corresponding noncyclic example. Since
\(1-\varepsilon/c\ge\theta=(1-2\varepsilon)/(1-\varepsilon)\),
the expected cost is at least \(c\mathsf C_n(\theta)\).

Conversely, declare noncyclic without a query with probability
\(\varepsilon\). Otherwise draw an optimal subset, which exists by
compactness of the finite probability simplex. Inspect the selected
counts. If any is positive, complete the test of
Proposition~\ref{prop:first}. If all are zero, declare cyclic.
A cyclic input has error \(\varepsilon\). For a noncyclic input the
error is at most \((1-\varepsilon)(1-\theta)=\varepsilon\), since
its support contains an \(S_i\). On the specified input no further
queries are made.
\end{proof}

Each coordinate belongs to at most three indexed sets \(S_i\), or at
most two for odd \(n\). Indeed \(j\) can occur only for \(i=j,j/2\)
or \((n-j)/2\). Thus the worst-input expected cost is at least
\((1-2\varepsilon)m/3\), with denominator two for odd \(n\).
The formula for the simple input in \ref{app:cost} can give a
stronger lower bound. For \(n=10\)
the sets are \(\{1,2\},\{2,4\},\{3,4\},\{2,4\},\{5\}\), giving
\(\mathsf C_{10}(\theta)=3\theta\) by the disjoint first, third and
last sets and the cover \(\{2,4,5\}\).

\begin{example}[Exact queries in dimension five]\label{ex:five}
For \(n=5\), the minimum worst-input expected cost of an adaptive
exact-query test is \(2(1-2\varepsilon)\), twice the optimum on a
simple module. Both values hold over every finite field, even when
the operator is required to be invertible.

Since \(S_1=S_2=\{1,2\}\), the random set must be nonempty with
probability at least \(\theta\). Taking \(\{1\}\) with probability
\(\theta\) and otherwise taking the empty set gives
\(\mathsf C_5(\theta)=\theta\).
Theorem~\ref{thm:cost} thus gives \(1-2\varepsilon\) on a simple module.

To force two separate queries, compare two noncyclic modules
with the \emph{same} cyclic module. Let \(n=5d\) with \(d\ge1\)
and choose monic irreducibles \(f_r\) of degree \(r\) with nonzero
constant term for \(r=d,2d,3d\). The block \(R/(f_d^5)\) has
polynomial \(Y_d(z)=\sum_{a=0}^{5}z^{ad}\). For \(k=d,2d\), the
noncyclic module \((R/(f_k))^2\oplus R/(f_{5d-2k})\) has polynomial
\[
 (1+(q^k+1)z^k+z^{2k})(1+z^{5d-2k})
 =Y_d(z)+q^k(z^k+z^{5d-k}).
\]
The two primary factors are distinct since \(k\ne5d-2k\).
In each product the exponents \(0,k,2k\) and their translates by
\(5d-2k\) exhaust \(0,d,\ldots,5d\) without repetition.

For each \(k\), couple the runs on the cyclic module and the
corresponding noncyclic module using the same random choices.
After folding by symmetry, the runs agree until the test queries
\(k\), the only differing coordinate. Their probabilities of declaring cyclic
differ by at least \(1-2\varepsilon\). Thus on the common cyclic
input each of \(d,2d\) is queried with probability at least
\(1-2\varepsilon\), giving expected cost at least \(2(1-2\varepsilon)\).
For \(d=1\) these are all the first-half coordinates. With probability
\(1-2\varepsilon\) query both and apply Proposition~\ref{prop:first}.
Otherwise guess by a fair coin. This attains the bound on every
input with error \(\varepsilon\). In the two-query branch one may
stop and declare cyclic if \(X_1=0\), since every noncyclic support
contains \(\{1,2\}\). This also attains the simple-module optimum.
\end{example}

For \(d>1\) this argument gives only a lower bound. We do not
determine the optimal worst-input cost of adaptive exact queries
in general dimension.

%% file: realization.tex
\section{Realization over a prescribed field}\label{sec:realization}

Fix a prime power \(q\) and a monic polynomial \(X\in\Z[z]\) of degree
\(n\ge 1\) with nonnegative coefficients, constant term \(1\) and all
roots on the unit circle. We ask whether \(X\) counts invariant subspaces
of some operator over \(\F_q\). Put
\[
 h=\begin{cases}
 \lfloor [z]X/3\rfloor,&q=2,\\
 0,&q>2.
 \end{cases}
\]
By Remark~\ref{rem:exception-count}, any realization has exactly \(h\)
exceptional components. We must therefore have \(h\le 2\) and
\((1+z)^{3h}\mid X\). If either test fails there is no realization.
Otherwise let \(Y=X/(1+z)^{3h}\). We need no separate sign test on
\(Y\). A successful matching will express it as a product of geometric
sums with nonnegative coefficients.

\subsection{Matching after cancellation}
Write \(\nu_r\) for the multiplicity of \(\Phi_r\) in \(Y\).
As \(Y(1)>0\), we have \(\nu_1=0\). The cyclotomic factorization and
M\"obius inversion give the unique finitely supported integer sequence
\((c_j)_{j\ge 1}\) satisfying
\begin{equation}\label{eq:realization-exponents}
 Y(z)=\prod_{j\ge 1}(1-z^j)^{c_j},
 \qquad c_j=\sum_{k\ge 1}\mu(k)\nu_{jk}.
\end{equation}
Indeed \(\nu_r=\sum_{k\ge 1}c_{rk}\), and the constant term fixes the sign.
In particular \(\sum_j c_j=0\). This is the usual conversion from
cyclotomic factors to a quotient of products of geometric sums
\cite{BilleySwanson}.

For \(d\ge 1\), let \(I_q(d)\) be the number of monic irreducible
polynomials of degree \(d\) over \(\F_q\). After reserving \(h\) linear
factors, the number still available in degree \(d\) is
\[
 A_d=I_q(d)-h\mathbf{1}_{d=1},
 \qquad I_q(d)=\frac{1}{d}\sum_{k\mid d}\mu(k)q^{d/k}
\]
by the standard irreducible polynomial count \cite{LidlNiederreiter}.
Set \(s_d=\max\{-c_d,0\}\) and \(t_j=\max\{c_j,0\}\).

A divisibility matching between denominator and numerator exponents
is a sufficient condition for nonnegativity of such a quotient
\cite[Proposition~4.1(3) and Remark~4.3]{GLY}.
For invariant-subspace polynomials, matching after cancellation is
necessary as well. The supply of distinct irreducible polynomials
is a further restriction specific to the field.

\begin{theorem}\label{thm:realization}
With the preliminary tests above satisfied, \(X\) is realizable over
\(\F_q\) if and only if \(s_d\le A_d\) for every \(d\) and there is a
perfect matching from \(s_d\) copies of each \(d\) to \(t_j\) copies of
each \(j\), in which \(d\) may be matched to \(j\) only when \(d\mid j\).
Equivalently, the matching condition is
\begin{equation}\label{eq:realization-Hall}
 \sum_{d\in S}s_d\le
 \sum_{\substack{j\ge 1\\ d\mid j\ \text{for some } d\in S}}t_j
 \qquad\text{for every }S\subseteq\{d:s_d>0\}.
\end{equation}
\end{theorem}

\begin{proof}
Given a realization of \(X\), remove its \(h\) exceptional components.
By Theorem~\ref{thm:criterion}, every remaining primary component has
one part \(e\). If its irreducible factor has degree \(d\), it contributes
\((1-z^j)/(1-z^d)\) to \(Y\), where \(j=d(e+1)\).
Represent it by an edge \(d\to j\). Thus each edge goes to a strict
multiple of its initial vertex. The indegree minus the outdegree at
\(d\) equals \(c_d\), and the outdegree is at most \(A_d\).

Whenever two edges form a path \(i\to d\to j\), replace them by
\(i\to j\). This preserves every degree difference and never increases
an outdegree. Divisibility is transitive, so each new edge is allowed.
The process terminates since it reduces the number of edges. The
remaining edges go from vertices with \(c_d<0\) to vertices with
\(c_j>0\), giving the required matching and the bounds \(s_d\le A_d\).

Conversely, choose \(h\) distinct linear factors for the exceptional
components. For the \(s_d\) matched edges starting at \(d\), choose
distinct unused monic irreducibles of degree \(d\). An edge \(d\to j\)
assigned to \(f\) gives the companion matrix of \(f^{j/d-1}\).
The exponent is positive because the two vertex sets have disjoint
supports. For each reserved linear \(f\) use the two companion matrices
of \(f^2\) and \(f\). The direct sum has polynomial \(X\) by
\eqref{eq:primary-product} and \eqref{eq:realization-exponents}, so its
dimension is \(n\).

Finally the two sides have equal cardinalities since \(\sum_j c_j=0\).
Copies of a given \(d\) have identical neighbors, so Hall's theorem
\cite{Hall} reduces to \eqref{eq:realization-Hall}.
\end{proof}

\subsection{Counting similarity classes}
Shortening a path preserves existence but can change the elementary
divisors. To count the fiber of \(X\), we retain every array of edge
multiplicities before shortening.

\Needspace{10\baselineskip}
\begin{corollary}\label{cor:class-count}
Let \(m_{dj}\) range over arrays of nonnegative integers indexed by
\(1\le d<j\le 2n\) with \(d\mid j\), setting all other entries to zero.
Write \(r_d=\sum_jm_{dj}\) and impose
\[
 \sum_i m_{id}-r_d=c_d,\qquad r_d\le A_d\qquad(d\ge 1).
\]
Subject to the preliminary tests, the number of similarity classes
realizing \(X\) is
\begin{equation}\label{eq:class-count}
 \binom{q}{h}\sum_m\prod_{d=1}^{2n}
 \frac{A_d!}{(A_d-r_d)!\prod_j m_{dj}!},
\end{equation}
where the sum is over the arrays satisfying the indicated constraints.
\end{corollary}

\begin{proof}
Before any paths are shortened, \(m_{dj}\) counts the degree \(d\)
irreducibles with one part of size \(j/d-1\). Each contributes \(j-d\)
dimensions, and \(j\ge 2d\) implies \(j\le 2(j-d)\le 2n\).
In particular, any nonzero \(c_j\) with \(j>2n\) rules out a realization.
Conversely, every admissible array produces realizations by the same
companion matrix construction. There are \(\binom{q}{h}\) choices of the
reserved factors. For each \(d\) we distribute the remaining \(A_d\)
irreducibles among groups of sizes \(m_{dj}\) and an unused group of
size \(A_d-r_d\). Within a group the order of the assigned factors
is immaterial. Different assignments to groups give different elementary
divisors, hence different similarity classes. If \(Y=1\), the matching
is empty and the only array is zero, since every edge increases its
vertex index. The count is then \(\binom qh\).
\end{proof}

\noindent\emph{Recovering the exponents without factoring \(Y\).}
For a realization let \(N=\deg Y=n-3h\). Each edge \(d\to j\)
contributes \(j-d\) to \(N\) and at most \(j+d\le3(j-d)\) to
\(\sum_k k|c_k|\). Hence at most \(\sqrt{6N}\) exponents are nonzero,
since \(t\) distinct positive indices sum to at least \(t(t+1)/2\).
The case \(N=0\) is immediate. For \(1\le k\le N\), formal logarithmic
differentiation gives the triangular system
\[
 -[z^k]\frac{zY'(z)}{Y(z)}=\sum_{j\mid k}j c_j .
\]
Only one edge, if any, can end above \(N\), since it consumes more
than \(N/2\) dimensions. None can start there. Thus the sum of the
recovered exponents must be \(0\) or \(-1\). In the latter case append
a single exponent \(+1\) at \(N-\sum_{j\le N}j c_j\), necessarily in
\((N,2N]\). Reject if these constraints fail. For an input of unknown
realizability, verify \eqref{eq:realization-exponents} by clearing
denominators before applying the matching test.

\begin{example}[Counting the six-dimensional fiber]\label{ex:four-classes}
Return to Example~\ref{ex:companion}. Over \(\F_2\) the polynomial
\[
 X(z)=(1+z^2)(1+z^4)=\frac{1-z^8}{1-z^2}
\]
has exactly four similarity classes in dimension six. The only paths
from \(2\) to \(8\) are the direct edge and \(2\to 4\to 8\). There is one
irreducible quadratic and there are three irreducible quartics, giving
the class of \(C(f^3)\) for the first path and three classes of type
\(C(fg)\) for the second. Counting only the shortened path would
miss the latter three.

For \(X=(1+z)^3\) the two choices of the exceptional eigenvalue
give two classes over \(\F_2\). For \(X=(1+z)^5\), removing the one
forced exception leaves \(Y=(1+z)^2\) and \(s_1=2>A_1=1\).
Thus no class exists in this case.
\end{example}

\subsection{Realization for two coprime weights}
Let \(a,b>1\) be coprime integers, \(L,m\ge1\) integers, and \(t=z^L\).
Consider
\[
 X(z)=\frac{(1-t^{ab})(1-t^m)}{(1-t^a)(1-t^b)}.
\]
Billey and Swanson \cite[Lemma~28(1)--(3)]{BilleySwanson}, with
numerator exponents \(Lab,Lm\) and denominator exponents \(La,Lb\),
show that \(X\) is a cyclotomic product and that its coefficients
are nonnegative exactly when \(m\in S=a\mathbb N_0+b\mathbb N_0\).

One can see the sign criterion from the semigroup series
\cite{Moree}. Every element of \(S\) has a unique
expression \(ai+bj\) with \(0\le i<b\) and \(j\ge0\). It follows that
\[
 \frac{1-t^{ab}}{(1-t^a)(1-t^b)}=\sum_{k\in S}t^k,\qquad
 [z^{Lk}]X=\mathbf1_S(k)-\mathbf1_S(k-m).
\]
The latter difference is nonnegative for every \(k\) precisely when
\(m+S\subseteq S\), or \(m\in S\). Realization over a finite field
imposes the following further condition.

\begin{corollary}\label{prop:two}
Over any given finite field, \(X\) is realizable if and only if
\(a\mid m\) or \(b\mid m\).
\end{corollary}

\begin{proof}
Any realization requires \(m\in S\), so \([z]X=0\) and \(h=0\).
If neither divisibility holds, the sources \(La,Lb\) can only use
the single target \(Lab\), violating \eqref{eq:realization-Hall}.
If \(a\mid m\), match \(La\) to \(Lm\) and \(Lb\) to \(Lab\).
The case \(b\mid m\) is symmetric. Equal endpoints cancel for
\(m=a\) or \(m=b\), and \(m=ab\) supplies two copies of \(Lab\).
Each remaining source has a different degree, so one irreducible
of each required degree suffices. Apply Theorem~\ref{thm:realization}.
\end{proof}

\begin{example}\label{ex:unmatched}
For \(m\ge 5\) coprime to \(6\), consider
\begin{align*}
 X(z)&=\Phi_6(z)(1+z+\cdots+z^{m-1})
      =\frac{(1-z^m)(1-z^6)}{(1-z^2)(1-z^3)}\\
     &=1+z^2+z^3+\cdots+z^{m-1}+z^{m+1}.
\end{align*}
We have \(h=0\) in every characteristic. Neither \(2\) nor \(3\)
divides \(m\), so the vertex \(m\) has no neighbor. Thus \(X\) is
unrealizable over every finite field.

For \(m=5\) this is the Hilbert series in
\cite[Example~59]{BilleySwanson}. In fact the entire family consists of
Hilbert series of weighted complete intersections. Give \(x,y\) weights
\(2,3\) over a field \(\mathbb{L}\) and take
\[
 \mathbb{L}[x,y]/(x^{(m-3)/2}y,\ x^3+y^2).
\]
The two forms are coprime, hence form a regular sequence of degrees
\(m,6\), giving the displayed series. The criterion for a homogeneous
system of parameters over \(\C\) in \cite[Proposition~3.3]{GLY} counts
degrees in the additive semigroup generated by a set of weights.
In \eqref{eq:realization-Hall} the corresponding degrees must be
multiples of at least one individual weight.
\end{example}

%% file: distribution.tex
\section{Invariant lines under two sampling rules}\label{sec:law}

Let \(\mathcal E\) be the event that \(X_B\) is cyclotomic.
Theorem~\ref{thm:criterion} characterizes the matrices in \(\mathcal E\).
We compare two experiments conditional on \(\mathcal E\). In the first
we choose a matrix uniformly, so a similarity class receives weight
proportional to its size. In the second we choose a similarity class
uniformly. Both experiments have invertible versions, obtained by
excluding the linear factor \(x\).

\Needspace{14\baselineskip}
\subsection{Uniform matrices}

\begin{theorem}\label{thm:law}
Let \(\ell\) be the number of permitted monic linear factors.
Choose \(B\) uniformly from \(\mathcal M_{n,\ell}\), where
\(\mathcal M_{n,q}=M_n(\F_q)\) and
\(\mathcal M_{n,q-1}=\GL_n(\F_q)\). For fixed \(q\) the conditional
probability generating function of the number of invariant lines satisfies
\[
 \lim_{n\to\infty}\mathbb E\big[v^{X_1}\mid\mathcal E\big]=
 \begin{cases}
 \displaystyle \left(\frac{8+16v+v^3}{25}\right)^{\ell},&q=2,\\[6pt]
 \displaystyle \left(\frac{(q-1)^2+qv}{(q-1)^2+q}\right)^{\ell},&q>2.
 \end{cases}
\]
The limit holds coefficientwise. In particular, conditional on
\(\mathcal E\), the limiting probability of a noncyclic binary matrix
is \(49/625\) for all matrices and \(1/25\) for invertible matrices.
\end{theorem}

\begin{proof}
We adapt the primary generating function for cyclic matrices
\cite{Wall} by marking the contribution of each linear factor.
For a similarity class with module \(M\), its cardinality divided by
\(\lvert\GL_n(\F_q)\rvert\) is \(1/\lvert\Aut_R M\rvert\),
where \(R=\F_q[x]\). Homomorphisms between components for distinct
irreducibles vanish, so these weights multiply over primary components.

For a fixed irreducible of degree \(d\), the contribution of an absent
factor or a single cyclic summand is
\begin{equation}\label{eq:single-mass}
 S_d(u)=1+\sum_{e\ge1}\frac{u^{de}}{q^{d(e-1)}(q^d-1)}
       =\frac{1+u^d/(q^d(q^d-1))}{1-u^d/q^d}.
\end{equation}
Indeed, the automorphisms of \(R/(f^e)\) are multiplication by its
units. A nonempty cyclic linear component contributes one invariant
line. An exceptional component contributes three lines, occupies three
dimensions and has eight automorphisms. To see the last count, write
\(s=x-a\) at the eigenvalue \(a\). An endomorphism of
\(M=\F_2[s]/(s^2)\oplus\F_2[s]/(s)\) has the form
\[
 \begin{pmatrix}a_0+a_1s&b_0s\\c_0&d_0\end{pmatrix},
 \qquad a_0,a_1,b_0,c_0,d_0\in\F_2 .
\]
It is invertible precisely when \(a_0=d_0=1\). Indeed,
invertibility modulo \(s\) is necessary, and suffices since an
endomorphism with image \(U\) satisfying \(M=U+sM\) also satisfies
\(M=U+s^2M=U\). Thus three binary parameters are free.

Marking the lines gives one factor
\[
 L_q(u,v)=1+\frac{vu}{(q-1)(1-u/q)}
             +\mathbf 1_{q=2}\frac{v^3u^3}{8}
\]
per allowed linear polynomial. Counting the empty matrix once gives
\begin{equation}\label{eq:marked-mass}
 \sum_{n\ge0}\frac{u^n}{|\GL_n(\F_q)|}
 \sum_{\substack{B\in\mathcal M_{n,\ell}\\ X_B\ \text{cyclotomic}}}v^{X_1}
 = L_q(u,v)^\ell \prod_{d\ge2} S_d(u)^{I_q(d)}.
\end{equation}
In particular, using \(\lvert\GL_n(\F_q)\rvert\) in both cases has
no effect on the conditional probabilities.

Unique factorization of monic polynomials over \(\F_q\) yields
\(\prod_{d\ge1}(1-(u/q)^d)^{-I_q(d)}=(1-u)^{-1}\).
The nonlinear product omits all \(q\) linear factors even when only
\(\ell=q-1\) of them are allowed in the matrix. Thus
\[
 \prod_{d\ge2} S_d(u)^{I_q(d)}=\frac{H_q(u)}{1-u},
 \qquad
 H_q(u)=(1-u/q)^q
 \prod_{d\ge2}\left(1+\frac{u^d}{q^d(q^d-1)}\right)^{I_q(d)} .
\]
Since \(I_q(d)\le q^d/d\), the last product converges locally
uniformly for \(|u|<q\), and \(H_q(1)>0\). For every \(1<\rho<q\),
subtracting the simple pole at \(1\) in \eqref{eq:marked-mass} and
applying Cauchy's estimate gives, coefficientwise in \(v\),
\[
 [u^n]\frac{L_q(u,v)^\ell H_q(u)}{1-u}
 =L_q(1,v)^\ell H_q(1)+O_{q,\rho}(\rho^{-n}).
\]
Dividing by the same expression at \(v=1\) gives the limit.
In the binary case the terms of degree at most two come precisely
from choosing no exceptional component. Their limiting mass is
\((24/25)^\ell\). The complementary probabilities give the assertion.
\end{proof}

\begin{example}\label{ex:four}
For \(q=2\) and \(n=4\) an exceptional component has dimension
three. The remaining dimension must belong to the other eigenvalue.
There are two choices of the exceptional eigenvalue, \(15\) choices of
its primary hyperplane, and \(8\) choices of a complementary line.
On the hyperplane, subtract the eigenvalue. The resulting square-zero
map of rank one is specified by its image line and a kernel plane
containing that line. These have \(7\) and \(3\) choices, respectively,
and the induced isomorphism from the quotient to the image is unique.
Hence exactly \(2\cdot15\cdot8\cdot7\cdot3=5\,040\) matrices in
\(M_4(\F_2)\) are noncyclic with cyclotomic \(X_B\). Each has
\(X_B=(1+z)^4\), and none is invertible.
\end{example}

\subsection{From classes to matrices in one fiber}
The same weights refine Corollary~\ref{cor:class-count}. To count matrices
realizing \(X\), multiply the summand of \eqref{eq:class-count} for \(m\) by
\[
 |\GL_n(\F_q)|\,8^{-h}
 \prod_{\substack{1\le d<j\le 2n\\d\mid j}}
 \big(q^{j-2d}(q^d-1)\big)^{-m_{dj}} .
\]
Indeed each edge \(d\to j\) corresponds to the exponent \(e=j/d-1\)
in \eqref{eq:single-mass}, and each exceptional factor has weight \(1/8\).
For invertible realizations replace \(q\) by \(q-1\) in the binomial
coefficient and decrease \(A_1\) by one, with zero realizations if
\(h>q-1\).

Consider the polynomial in Example~\ref{ex:four-classes}. All four
classes are invertible. For each characteristic polynomial \(\chi\),
the units of \(\F_2[x]/(\chi)\) act by multiplication. Their number
equals both the centralizer order in \(\GL_6(\F_2)\) and the number of cyclic vectors.
As each binary line has just one nonzero vector, these orders are the
splitting-line counts of Example~\ref{ex:companion}. Consequently the
total number of matrices divided by \(|\GL_6(\F_2)|\) is
\(1/48+3/45=7/80\). Table~\ref{tab:six} shows that a class drawn
uniformly has probability \(1/4\) of type \(f^3\), whereas a matrix
drawn uniformly has probability \((1/48)/(7/80)=5/21\) of that type.

\begin{table}[htbp]
\centering
\caption{The fiber of \(1+z^2+z^4+z^6\) over \(\F_2\).
The probabilities condition on this fiber. Splitting lines are counted
per matrix.}
\label{tab:six}
\smallskip
\begin{tabular}{@{}lrrrr@{}}
\toprule
& & & \multicolumn{2}{c}{Probability of the type}\\
\cmidrule(l){4-5}
Type & Classes & Splitting lines & Uniform class & Uniform matrix\\
\midrule
\(f^3\) & 1 & 48 & \(1/4\) & \(5/21\)\\
\(fg\)  & 3 & 45 & \(3/4\) & \(16/21\)\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Uniform similarity classes}
We now condition only on \(\mathcal E\). When \(q>2\), the root condition restricts us to cyclic classes.
Their characteristic polynomials are in bijection with all monic
degree-\(n\) polynomials, with nonzero constant term in the invertible
case. Here \(X_1\) counts distinct linear factors. For all matrices
the resulting class law is the known distribution of distinct zeros
\cite{Knopfmacher}, also stated in \cite[Corollary~3]{KuttnerWang}.
Indeed, for \(n\ge q\), interpolation makes the \(q\) evaluations
of a uniform monic polynomial independent and uniform in \(\F_q\).
Conditioning on a nonzero value at zero leaves the other \(q-1\)
evaluations unchanged. The binary exception modifies this law.

\begin{corollary}\label{cor:class-law}
Choose a similarity class uniformly among those in
\(\mathcal M_{n,\ell}\) with cyclotomic \(X_B\), in the notation of
Theorem~\ref{thm:law}. Its probability generating function for \(X_1\) is
\[
 \begin{cases}
 \displaystyle\left(\frac{8+8v+v^3}{17}\right)^\ell,
       &q=2,\quad n\ge 2+3\ell,\\[5pt]
 \displaystyle\left(\frac{q-1+v}{q}\right)^\ell,
       &q>2,\quad n\ge q .
 \end{cases}
\]
In particular the exact proportion of noncyclic classes over \(\F_2\)
is \(33/289\) among all such classes for \(n\ge8\) and \(1/17\)
among the invertible ones for \(n\ge5\).
\end{corollary}

\begin{proof}
Give each primary choice weight one. Every nonlinear irreducible of
degree \(d\) contributes \((1-u^d)^{-1}\), and each permitted linear
factor contributes \(1+vu/(1-u)+\mathbf 1_{q=2}v^3u^3\).
Unique factorization gives the class enumerator
\[
 \frac{(1-u)^{q-\ell}}{1-qu}
 \big(1-u+vu+\mathbf 1_{q=2}(1-u)v^3u^3\big)^\ell .
\]
Write \(T(u,v)\) for its numerator. Its degree in \(u\) is at most
\(q+3\ell\) for \(q=2\) and \(q\) otherwise. Once \(n\) reaches this
bound, the coefficient of \(u^n\) equals \(q^n T(1/q,v)\).
Dividing by its value at \(v=1\) proves the formula. For \(q=2\)
the chance of avoiding an exception is \((16/17)^\ell\).
For a direct count in the binary case, choose the \(h\) exceptional
factors. The remaining monic polynomial has degree \(d=n-3h\) and
must avoid those factors and any excluded linear factor.
Inclusion--exclusion gives
\[
 N_h=\binom{\ell}{h}\sum_{j=0}^{\min(d,\,2-\ell+h)}
 (-1)^j\binom{2-\ell+h}{j}2^{d-j}
\]
classes, with an empty sum for \(d<0\). For \(\ell=2\), the counts
\((N_0,N_1,N_2)\) at \(n=8,7\) are respectively \((256,32,1)\)
and \((128,16,0)\). For \(\ell=1\), the counts \((N_0,N_1)\) at
\(n=5,4\) are \((16,1)\) and \((8,0)\). The preceding proportions
\(1/9\) and \(0\) show that neither binary starting dimension can be
reduced.
\end{proof}

\input{marked}

%% file: marked.tex
\subsection{Sampling a class by marking one vector}

A random vector converts the first sampling rule into the second.
Take a uniform \(B\) in \(\mathcal M_{n,\ell}\) and an independent
uniform \(v\in V\), including zero. Put \(G=\GL_n(\F_q)\). The
following test uses only linear algebra over \(\F_q\).

\begin{enumerate}
\item Start with \(T=I\). For \(q=2\) only, take each \(a\in\F_2\)
in turn and put \(N=B-aI\). If \(\dim\ker N\ge2\), require
\[
 (\dim\ker N,\dim\ker N^2,\dim\ker N^3)=(2,3,3).
\]
If the triple differs, reject. If it agrees, replace \(T\) by
\(TN^2\). When \(\dim\ker N<2\), leave \(T\) unchanged.
\item Accept if the rank of the matrix with columns
\(Tv,BTv,\ldots,B^{n-1}Tv\) equals \(\operatorname{rank}T\).
\end{enumerate}

\begin{proposition}\label{prop:mark}
Each similarity class satisfying \(\mathcal E\) contributes exactly
\(|G|\) accepted pairs \((B,v)\). No other class contributes.
Thus the class of an accepted pair is uniform among the passing
classes. The acceptance probability exceeds \(9/32\) on all matrices
and is at least \(1-1/q\) on invertible matrices.
\end{proposition}

\begin{proof}
The successive increments in the kernel dimensions count the blocks
at \(x-a\) of length at least \(1,2,3\), respectively. Increments
\(2,1,0\) specify precisely the partition \((2,1)\). Multiplication
by \(N^2\) kills this component and is invertible on the others.
Thus \(U=\operatorname{im}T\) is the sum of the remaining components.
Since \(T\) commutes with \(B\), the rank test asks whether \(Tv\)
generates \(U\). By Theorem~\ref{thm:criterion} this is possible
exactly for passing classes, including the case \(U=0\).

For such a \(B\) with \(h\) exceptions, the projection of \(v\)
onto \(U\) must generate \(U\), as \(T|_U\) is an automorphism.
The generators of a nonzero cyclic module correspond to units in
its quotient ring, so there are \(|\Aut_R U|\) choices, also valid
for \(U=0\) with one choice. Each exception contributes eight free
vector choices, equal to its automorphism group order. Hence the
number of acceptable marks is \(8^h|\Aut_R U|=|C_G(B)|\), where
\(C_G(B)\) denotes the centralizer. Multiplying by the size
\(|G|/|C_G(B)|\) of the class proves the first assertion.

There are \(q^n\) cyclic classes on all matrices, giving acceptance
probability at least
\[
 \frac{|G|}{q^{n^2}}=\prod_{i=1}^n(1-q^{-i})>9/32 .
\]
For \(n\ge2\) the first two factors give at least \(3/8\), and the
rest give at least \(1-\sum_{i=3}^n2^{-i}>3/4\). The bound for
\(n=1\) is immediate. For invertible matrices there are
\(q^n-q^{n-1}\) cyclic classes, giving the stated bound upon division
by \(q^n\).
\end{proof}

The equal-pair count persists on any nonempty union of passing
classes, though the acceptance bounds need not persist. On the
fiber in Table~\ref{tab:six}, the mean number of splitting lines
is the arithmetic mean of \(48,45,45,45\), namely \(183/4\), under
uniform class sampling. Under uniform matrix sampling the reciprocal
weights give the harmonic mean \(4/(7/80)=320/7\).

%% file: tail.tex
\section{The rate of convergence for matrices}\label{sec:tail}

Let \(F_\ell(u,v)\) denote the series in \eqref{eq:marked-mass}, let
\(d_n=[u^n]F_\ell(u,1)\), and put \(\kappa=L_q(1,1)^\ell H_q(1)\).
For a set \(K\) of nonnegative integers, write \(p_n\) for the
conditional probability that \(X_1\in K\) given \(\mathcal E\), and
\(p\) for its limit. We use the empty matrix at \(n=0\).
Wall's unmarked cyclic-matrix product has a natural boundary
\cite[Propositions~5.1--5.2 and the remark on p.~268]{Wall}.
The issue here is whether the boundary survives division of the event
mass by the total mass separately in each dimension.

\begin{theorem}\label{thm:rate}
If \(0<p<1\), then
\[
 p_n=p+\gamma_K q^{-n}+e_n,\qquad
 \gamma_K=\mathbf 1_{\ell=q}\frac{p-\mathbf 1_{q\in K}}{(q-1)\kappa},
 \qquad \limsup_{n\to\infty}|e_n|^{1/n}=q^{-2}.
\]
In fact \(\sum_{n\ge0}e_nu^n\) has the circle \(|u|=q^2\) as a natural
boundary.
\end{theorem}

\begin{proof}
We first apply Wall's factorization, keeping the marked linear
factors separate.
Set \(x=u/q^2\), \(J=(1-u/q)L_q(u,v)\), and
\[
 R(u)=\prod_{d\ge2}\left(1+
 \frac{x^d}{(q^d-1)(1+x^d)}\right)^{I_q(d)}.
\]
This product converges locally uniformly for \(|u|<q^2\), by
\(I_q(d)\le q^d/d\). Factoring out
\(\prod_{d\ge1}(1+x^d)^{I_q(d)}=(1-qx^2)/(1-qx)\) and removing
the linear terms gives
\begin{equation}\label{eq:continued}
 F_\ell(u,v)=\frac{(1-u/q)^{q-\ell-1}(1-qx^2)J^\ell}{(1-u)(1+x)^q}R(u).
\end{equation}
At \(u=q\), unique factorization yields
\[
 R(q)=\prod_{d\ge2}(1-q^{-2d})^{-I_q(d)}
     =\frac{(1-q^{-2})^q}{1-q^{-1}}.
\]
Since \(J(q,v)=qv/(q-1)\), the value of \((1-u/q)F_\ell\) at \(q\)
is \(-\mathbf1_{\ell=q}v^q/(q-1)\). Removing the poles at \(1\) and
\(q\) gives, for \(q<\rho<q^2\),
\begin{equation}\label{eq:second}
 [u^n]F_\ell(u,v)= H_q(1)L_q(1,v)^\ell
 -\mathbf1_{\ell=q}\frac{v^q q^{-n}}{q-1}+O_{q,\rho}(\rho^{-n})
\end{equation}
coefficientwise. In particular,
\(d_n=\kappa-\mathbf1_{\ell=q}q^{-n}/(q-1)+O_{q,\rho}(\rho^{-n})\).
Sum \eqref{eq:second} over \(K\) and subtract \(p d_n\). The constant
terms cancel, leaving \(\kappa\gamma_K q^{-n}+O_{q,\rho}(\rho^{-n})\).
Since \(\kappa>0\) and \(d_n=\kappa+O_q(q^{-n})\), division by \(d_n\)
adds an error of order \(q^{-2n}\), absorbed by \(O_{q,\rho}(\rho^{-n})\).
Thus \(\sum e_nu^n\) is analytic on \(|u|<q^2\).

For sharpness, let \(U_K(u)=\sum_{k\in K}[v^k]F_\ell(u,v)\).
The difference \(U_K(u)-pF_\ell(u,1)\) is \(R(u)\) times a nonzero
rational function, since its constant term is \(\mathbf1_{0\in K}-p\).
The zeros
\[
 q^2(1-q^{-d})^{1/d}\exp((2j+1)\pi i/d),\qquad
 d\ge2,\quad 0\le j<d,
\]
of the individual factors accumulate at every point of \(|u|=q^2\).
A nonzero rational factor cancels only finitely many of these zeros.
A meromorphic continuation through even one boundary point would
have zeros accumulating there, which is impossible for a nonzero
meromorphic function.

The definition of \(e_n\) gives the coefficientwise identity
\[
 U_K(u)-pF_\ell(u,1)=\gamma_K F_\ell(u/q,1)+\kappa\sum_{n\ge0}e_nu^n
                  +\sum_{n\ge0}(d_n-\kappa)e_nu^n.
\]
The first term on the right is meromorphic on \(|u|<q^3\) by
\eqref{eq:continued}, allowing a pole at \(u=q^2\). For each
\(q<\rho<q^2\), we have
\[
 (d_n-\kappa)e_n=O_{q,\rho}\big((q\rho)^{-n}\big).
\]
The last series is analytic on the union of the discs
\(|u|<q\rho\), hence on \(|u|<q^3\). Continuation of the middle
term through any point of \(|u|=q^2\) would therefore give a
meromorphic continuation of the left side there. The radius of
\(\sum e_nu^n\) is exactly \(q^2\), and the Cauchy--Hadamard formula
gives the limit superior. This argument requires no bound at
\(\rho=q^2\).
\end{proof}

\begin{corollary}\label{cor:sharp-binary}
Let \(p_n\) be the noncyclic proportion in \(M_n(\F_2)\) conditional
on \(\mathcal E\), and set \(\beta=49/625\). For \(2<\rho<4\),
\[
 p_n=\beta+\frac{338\,688}{12\,109\,375}\,2^{-n}+O_\rho(\rho^{-n}).
\]
We have \(p_n>\beta\) for all \(n\ge8\) and \(p_{n+1}<p_n\) for all
\(n\ge13\). Both starting dimensions are best possible.
\end{corollary}

The two thresholds answer different questions. The proportion first
stays above its limit in dimension eight, yet it increases from
dimension \(12\) to \(13\). To establish both starting dimensions,
\ref{app:binary} bounds the error in \eqref{eq:second} using
the circle \(|u|=3\) and checks the remaining coefficients exactly.

\section{Concluding remarks}\label{sec:conclusion}

The short coefficient test of Proposition~\ref{prop:first} uses several
dimensions. Theorem~\ref{thm:criterion} uses the root condition and
just one separate coefficient bound. To see why
the line count alone is insufficient, take a monic irreducible quadratic
\(f\) over \(\F_q\). Neither \(C(f^2)\) nor \(C(f)\oplus C(f)\) has
an invariant line. Their invariant-subspace polynomials are
\[
 1+z^2+z^4\qquad\text{and}\qquad 1+(q^2+1)z^2+z^4,
\]
respectively. In the second case the invariant planes are the
\(q^2+1\) lines of a two-dimensional space over \(\F_{q^2}\).
Only the first polynomial satisfies the root condition.
The converse difficulty occurs over \(\F_2\), where the root condition
alone admits the noncyclic matrix of Example~\ref{ex:binary}.

The integer remainder test also has a limitation. Modulo the
characteristic of \(\F_q\), \eqref{eq:primary-recurrence} reduces to
\(P_\lambda(t)\equiv tP_{\lambda^-}(t)+1\). Thus every primary
polynomial reduces to the chain polynomial of the same length.
The resulting product always divides \(D_{2n}\) modulo the
characteristic, by comparison with the cyclic operator having the same
characteristic polynomial. In the quadratic example above this
modular test would accept both cases even with the exact line bound.

Table~\ref{tab:binary-summary} quantifies the binary ambiguity.
With \(\ell\) permitted linear factors, the probability of avoiding all
exceptional components is \((24/25)^\ell\) in the matrix limit and
\((16/17)^\ell\) for classes after stabilization. These give different
answers even with the same invertibility restriction.

\begin{table}[htbp]
\centering
\caption{Probability of noncyclicity over \(\F_2\) conditional on
the root condition. The matrix column gives a limit as \(n\to\infty\).
The class column is exact from the indicated dimension on.}
\label{tab:binary-summary}
\smallskip
\begin{tabular}{@{}lcrrc@{}}
\toprule
Space & \(\ell\) & Uniform matrix & Uniform class & First stable \(n\) for classes\\
\midrule
\(M_n(\F_2)\) & 2 & \(49/625\) & \(33/289\) & 8\\
\(\GL_n(\F_2)\) & 1 & \(1/25\) & \(1/17\) & 5\\
\bottomrule
\end{tabular}
\end{table}

Once \(q\) and \(X_B\) are specified, cyclicity is constant on the
entire fiber. Even within a cyclic fiber, the number of splitting
lines can vary (Table~\ref{tab:six}). The matching criterion and the
class formula describe fibers for cyclotomic \(X_B\). They do not
classify the fibers of general invariant-subspace polynomials.

%% file: checks.tex
\appendix
\section{Sharp thresholds for binary matrices}\label{app:binary}

\begin{proof}[Proof of Corollary~\ref{cor:sharp-binary}]
Take \(q=\ell=2\). Under \(\mathcal E\), a noncyclic matrix has
one exceptional component with zero or one ordinary linear component,
or two exceptional components. Thus \(K=\{3,4,6\}\).
The product of the numerators in \eqref{eq:single-mass} at \(u=1\)
over all irreducibles is
\[
 \prod_{d\ge1}\left(\frac{1-2^{-6d}}{(1-2^{-2d})(1-2^{-3d})}
 \right)^{I_2(d)}
 =\frac{1-2^{-5}}{(1-2^{-1})(1-2^{-2})}=\frac{31}{12}.
\]
Replacing each linear cyclic mass \(3\) by \(25/8\) gives
\(\kappa=(31/12)(25/24)^2=19\,375/6\,912\). Since \(2\notin K\),
Theorem~\ref{thm:rate} gives \(\gamma_K=\beta/\kappa=338\,688/12\,109\,375\).

\smallskip
\noindent\emph{Uniform error bound.}
On \(|u|=3\), the sum of the absolute coefficients of \(J\) in \(v\)
is at most \((5/2)(1+27/8)+3<14\). Moreover,
\[
 |R(u)|\le\exp\left(\frac{64}{21}\sum_{d\ge2}\frac{(3/4)^d}{d}\right)<8,
\]
using \(2^d-1\ge3\cdot2^d/4\) and \(|1+x^d|\ge7/16\).
The sum is \(\log 4-3/4\), and \(65\log 2<48\) gives the strict bound.
The other factors of \eqref{eq:continued} have combined modulus at most
\(2(17/8)/(2(1/4)^2)=34\). Write \(\epsilon_{n,k}\) for the coefficient of
\(v^k\) in the remainder of \eqref{eq:second}. Moving the coefficient
integral past the two poles to this circle gives
\[
 \sum_k|\epsilon_{n,k}|\le 34\cdot14^2\cdot8\cdot3^{-n}
                         =53\,312\cdot3^{-n}.
\]
Set \(t_n=2^{-n}\), \(r_n=\sum_k\epsilon_{n,k}\) and
\(s_n=\sum_k(\mathbf1_K(k)-\beta)\epsilon_{n,k}\).
Since every weight in \(s_n\) has absolute value at most one, the
same bound holds for both errors. Thus
\[
 d_n=\kappa-t_n+r_n,\qquad (p_n-\beta)d_n=\beta t_n+s_n,\qquad
 |r_n|,|s_n|\le53\,312\cdot3^{-n}<\beta t_n/10\quad(n\ge40).
\]
The last inequality holds at \(40\) and improves by a factor \(2/3\)
at every step. Thus \(d_{n+1}-d_n>(1/2-3\beta/20)t_n>0\). The
excess numerator is positive and its successive ratio is at most
\((11/10)/(2\cdot9/10)=11/18\).

\smallskip
\noindent\emph{Finite comparisons.}
Write \(G=\prod_{d\ge2}S_d(u)^{I_2(d)}=\sum g_nu^n\).
The logarithmic derivative
gives \(g_0=1\) and, for \(n\ge1\),
\[
 ng_n=\sum_{j=1}^n g_{n-j}
 \sum_{\substack{d\mid j\\d\ge2}}d I_2(d)
 \left(2^{-j}-\left(\frac{-1}{2^d(2^d-1)}\right)^{j/d}\right).
\]
To obtain \(p_n\), multiply \(G\) by \(L_2(u,v)^2\) and extract
\([u^n]\). Divide the sum of the coefficients for \(K\) by the sum
for all powers of \(v\). For \(3\le n\le40\), only
\(5,7\) have \(p_n\le\beta\). For \(3\le n<40\), only \(5,7,10,12\)
have \(p_{n+1}\ge p_n\). In particular \(p_7<\beta<p_8\) and \(p_{13}>p_{12}\).
The accompanying \texttt{verify\_tail.py} checks the comparisons by
both this recurrence and a direct expansion of the Euler product
after the change \(u=2x\). The two methods agree for each coefficient
of \(v\) through dimension \(40\).
\end{proof}

\section{Finite checks}\label{sec:checks}
\setcounter{table}{0}
\renewcommand*{\theHtable}{B.\arabic{table}}

\noindent\emph{Checks used in the proof.}
The proof in \ref{app:binary} compares \(p_n\) with \(\beta\) for
\(3\le n\le40\) and \(p_{n+1}\) with \(p_n\) for \(3\le n<40\).
These two finite comparisons complete the proof of
Corollary~\ref{cor:sharp-binary}. They can be reproduced using the
recurrence there or the script \texttt{verify\_tail.py} in the
supplementary material.

\smallskip
\noindent\emph{Supplementary computations.}
The extension to dimension \(120\) and all tests below are checks on
the results. None is needed for the proofs. All five programs use
exact arithmetic. The programs were developed with AI assistance.
In particular, OpenAI Codex (GPT-6, OpenAI) helped implement the
splitting-line, query and marked-pair checks. The computations run without an AI service.

\smallskip
\noindent\emph{The coefficient restriction.}
In \texttt{verify\_congruence.py} we generate all monic products of
cyclotomic polynomials of degrees \(2\) through \(18\) with constant
term one. The factor \(\Phi_1\) can occur with any even multiplicity.
The congruence implies \(a_1-1=Q(1+kQ)\ne0\) for an integer \(k\),
so \(Q\le |a_1-1|\le e+1\). For each product of degree \(e\) we test
every integer \(2\le Q\le e+1\), including composites. The \(27\,737\)
products yield \(446\,380\) pairs \((P,Q)\). Exactly the three pairs
in Proposition~\ref{prop:congruence} pass.

\smallskip
\noindent\emph{Primary types and matrices.}
For every partition of sizes \(1\) through \(14\) and each
\[
 Q\in\{2,3,4,5,7,8,9,11,13,16,25,27\},
\]
the script \texttt{verify.py} computes the local polynomial in two ways, by
\eqref{eq:primary-recurrence} and by summing the numbers of submodules
of each possible type. Of the \(6\,084\) polynomials counted with their
parameters, the \(168\) single-part cases and the one exceptional case
were cyclotomic. To test a local polynomial of degree \(e\)
independently of the cutoff \(2e\), we used exact division by
\(\Phi_m\) for every \(\varphi(m)\le e\).
It suffices to consider \(m\le 2e^2\), since
\(\varphi(m)^2/m\ge 1/2\) by multiplication over prime powers.

For the matrices in Table~\ref{tab:matrices}, we enumerated subspaces
directly, tested their stability on a basis and looked for a cyclic
vector by computing successive images of a representative of every
line. The exceptional count of \(5\,040\) in the last row agrees with
Example~\ref{ex:four}. For all four companion matrices in
Table~\ref{tab:six}, we computed the spans of the successive images
of all \(64\) vectors. This gives \(48\) cyclic vectors for \(f^3\)
and \(45\) for each of the three choices of \(fg\).

\begin{table}[htbp]
\centering
\caption{Exhaustive matrix counts. The exceptional column counts only
noncyclic matrices with cyclotomic \(X_B\).}
\label{tab:matrices}
\smallskip
\begin{tabular}{@{}ccrrrr@{}}
\toprule
\(q\)&\(n\)&All matrices&Cyclic&Exceptional&Noncyclotomic\\
\midrule
2 & 3 &    512 &    412 &   42 &   58\\
3 & 3 & 19\,683 & 18\,666 &    0 & 1\,017\\
2 & 4 & 65\,536 & 50\,832 & 5\,040 & 9\,664\\
\bottomrule
\end{tabular}
\end{table}

We also generated the \(1\,392\) binary similarity classes in dimensions
one through eight. Weighting each class by its size recovers every
coefficient of \eqref{eq:marked-mass} through degree eight, both with
and without the invertibility constraint. Independently enumerating
nonnegative monic products of cyclotomic polynomials with no root at
one gives \(158\) candidates in these dimensions. The matching test
admits exactly the \(106\) distinct cyclotomic polynomials \(X_B\) arising from
the binary classes.

Here \emph{unlimited supply} means that the original \(X\) may be any
product of geometric sums as in \eqref{eq:geometric-product}. We drop
the bounds on the number of irreducibles and apply the matching
directly to \(X\). The formula for \(h\) uses the binary supply of two
linear polynomials and no longer applies. For example,
\((1+z+z^2)^3\) passes with unlimited supply, whereas removing
\((1+z)^3\) would fail. The first obstruction even with unlimited
supply occurs in degree six, at \(m=5\) in Example~\ref{ex:unmatched}.

\smallskip
\Needspace{11\baselineskip}
\noindent\emph{Fibers and stabilization.}
The script \texttt{verify\_fibres.py} compares the matching test, the
unshortened arrays of Corollary~\ref{cor:class-count} and their
centralizer weights with a second enumeration. The latter factors
monic polynomials to construct cyclic classes and adds every permissible
choice of exceptional components on disjoint linear factors.
Grouping the resulting classes in dimension six by factor degrees
and multiplicities gives both probabilities in each row of
Table~\ref{tab:six}. Table~\ref{tab:fibers} gives the cumulative counts for positive
dimensions. In particular, the predicted class counts and matrix counts
agree separately for every candidate, including those with empty fibers.

\begin{table}[htbp]
\centering
\caption{Cyclotomic products and their realizations in dimensions
\(1\) through \(N\). Each pair counts distinct polynomials and
similarity classes, respectively.}
\label{tab:fibers}
\smallskip
\begin{tabular}{@{}ccrrrrr@{}}
\toprule
&&&\multicolumn{2}{c}{All matrices}&\multicolumn{2}{c}{Invertible matrices}\\
\cmidrule(lr){4-5}\cmidrule(l){6-7}
\(q\)&\(N\)&Candidates&Polynomials&Classes&Polynomials&Classes\\
\midrule
2&8&158&106&576&63&271\\
2&9&240&153&1\,154&89&543\\
3&8&158&123&9\,840&101&6\,560\\
5&6&57&55&19\,530&53&15\,624\\
\bottomrule
\end{tabular}
\end{table}

For \(q=2\) the counts of classes by increasing \(X_1\) at \(n=8\)
are \((64,128,64,16,16,0,1)\). For invertible matrices at \(n=5\)
they are \((8,8,0,1)\). Normalizing the two rows gives precisely
the distributions in Corollary~\ref{cor:class-law}.

The flow computation also reproduces the class multiplicities from a
separate implementation for \(q=2,3,4,5\) up to dimension twelve.
Among \(933\) candidates for each field, respectively \(463,601,710,773\)
are realizable. We test the recovery of the exponents by logarithmic
differentiation on \(939\) distinct residual polynomials, including
the constant polynomial. The comparison of class counts includes zeros and uses a separate
digest for each field, covering \(4\cdot933=3\,732\) pairs in all.
The two-weight test in Corollary~\ref{prop:two}
agrees with direct expansion for all \(68\) parameter tuples of degree
at most twelve with \(a<b\). Of these, \(38\) give nonnegative
coefficients and \(31\) admit a realization.

\smallskip
\noindent\emph{Recognition and marked pairs.}
The script \texttt{verify\_recognition.py} enumerates invariant
subspaces and marks for representatives of all \(669\) classes for
\(q=2,3,5\) through dimensions \(6,4,3\), respectively. Of these,
\(401\) are cyclic, \(16\) have one permitted exception and \(1\)
has two. The remaining \(251\) fail the root condition. For each
class the integer remainder agrees with the partition test and
vanishes on reduction modulo the characteristic. Class sizes
use the centralizer formula, checked by direct enumeration of the
invertible matrices for \(145\) classes. We also check \(7\,168\)
query witness pairs through dimension \(64\), including \(15\)
comparisons with subspace enumeration. For Example~\ref{ex:five}
we enumerate the invariant subspaces of all three binary witnesses
in dimension five and check the polynomial identity for both choices
of \(k\) at \(1\le d\le40\) and integer \(2\le q\le15\)
(\(1\,120\) expansions, with no field assumption for this identity).
For \ref{app:cost}, the
integer and fractional covering numbers are checked through dimension
\(36\), and the rotation constructions are tested for \(246\)
cycle length and probability pairs.

\FloatBarrier
\input{cost}

\section*{Data and code availability}
The five Python programs in the ancillary directory \texttt{anc/}
generate their test cases from the parameters in \ref{app:binary}
and \ref{sec:checks}. They use only the standard library and were run
with CPython 3.12.10. The file \texttt{verification.log} contains
the recorded output. The file \texttt{reproduction.json} gives the
commands and SHA-256 checksums. The reference digests for the
separate class enumeration appear in \texttt{verify\_fibres.py}.
No external dataset is required.

\section*{Use of artificial intelligence}
OpenAI Codex and a second AI system assisted with mathematical
exploration, proof development, literature searches, programming and
drafting. OpenAI Codex (GPT-6, OpenAI) also assisted with revising
proofs, verification programs and exposition, and with preparing the
\LaTeX{} source and ancillary files for this preprint. The available
records do not identify the earlier model versions or the provider
of the second system.

%% file: cost.tex
\renewcommand{\thetheorem}{\Alph{section}.\arabic{theorem}}
\section{Evaluating the cost on a simple module}\label{app:cost}

Write \(n=2^a u\) with \(u\) odd, and set \(t=(u-1)/2\).
Let \(v_2(i)\) denote the exponent of \(2\) in \(i\) and put
\[
 s=\#\{1\le i\le\lfloor n/2\rfloor:v_2(i)<a,\ v_2(i)\text{ odd}\}.
\]
Let \(\mathcal D_u\) be the cycles of the permutation
\(k\mapsto\min(2k,u-2k)\) of \(1,\ldots,t\). This is doubling
on the nonzero residues modulo \(u\) identified up to sign. When
\(u=1\) there are no cycles. For \(0\le\theta\le1\) put
\[
 \psi_r(\theta)=
 \max\{r\theta/2,\ \lceil r/2\rceil-r(1-\theta)\}.
\]

\begin{proposition}\label{prop:cover}
The quantity in Theorem~\ref{thm:cost} satisfies
\[
 \mathsf C_n(\theta)=
 \begin{cases}
  \theta(s+t+1), &a\text{ odd},\\
  \theta s+\displaystyle\sum_{D\in\mathcal D_u}\psi_{|D|}(\theta),
   &a\text{ even}.
 \end{cases}
\]
At \(\theta=1\) this is the minimum number of zero answers
certifying cyclicity on the simple input.
\end{proposition}

\begin{proof}
Draw an arrow from \(i\) to \(\min(2i,n-2i)\), treating an arrow to
zero as a requirement on \(i\) alone. For \(0\le j<a\) put the
vertices with \(v_2(i)=j\) in level \(j\). Level \(a\) consists of
multiples of \(2^a\). Its arrows give the cycles
\(\mathcal D_u\) after division by \(2^a\). Below level \(a\),
each arrow goes up one level, except for \(n/2\) pointing to zero.
Each vertex \(k\) in a level \(1\le j<a\) has predecessor \(k/2\)
one level below.

The \(s\) vertices in odd levels below \(a\) have pairwise disjoint
edges from their predecessors \(k/2\), forcing expected cost at least
\(s\theta\). Selecting all \(s\) vertices together with probability
\(\theta\) meets the requirement for every edge between levels below
\(a\).

If \(a\) is odd, the \(t+1\) vertices at level \(a-1\) are
\(2^{a-1}r\) for odd \(1\le r\le u\). The last vertex points to
zero. The others map bijectively to level \(a\), since each pair
\(k,u-k\) contains one odd representative. These \(t\) edges and
the singleton are disjoint from one another and from the previous
lower-bound edges. They cost at least \((t+1)\theta\). Selecting
level \(a\) and \(n/2\) together with the previous \(s\) vertices
with probability \(\theta\) suffices.

If \(a\) is even and positive, level \(a-1\) was already selected
with probability \(\theta\). This covers the arrows from that level,
including the singleton, with the required probability. For \(a=0\)
there are no lower levels. In either case the remaining requirements
are internal to the cycles, disjoint from the lower-bound edges.

On a cycle with \(r\) vertices count all \(r\) arrows, including
both directions on a two-cycle. Selecting \(k\) vertices hits at
most \(2k\) arrows. If \(d\) arrows are missed, adding at most
\(d\) vertices covers the cycle, so \(k+d\ge\lceil r/2\rceil\).
Taking expectations gives the two lower bounds in \(\psi_r\).
For even \(r\), select alternating vertices with probability
\(\theta\) and otherwise none. For \(r=1\) select the vertex with
probability \(\theta\). For odd \(r=2h+1\ge3\), a uniformly rotated
set of \(h\) alternating vertices hits each arrow with probability
\(2h/r\). Adding one endpoint of the missed arrow gives a cover
of size \(h+1\). Mixing the rotated set with the empty set for
\(\theta\le 2h/r\), or with the cover for \(\theta\ge 2h/r\),
attains the respective linear bounds. Summing over cycles proves
the formula. At \(\theta=1\) every feasible random set is a cover
almost surely, giving the deterministic assertion.
\end{proof}